\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,xcolor,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,pdftitle={The Terminal Highway of Langton's Ant on Hyperbolic Square Tilings},pdfauthor={T. daesaka}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\W}{\mathcal W_q}
\newcommand{\Cq}{\mathbb Z/q\mathbb Z}
\newcommand{\word}[1]{\mathtt{#1}}
\newcommand{\supp}{\operatorname{Supp}}
\newcommand{\len}[1]{\lvert #1\rvert}
\newcommand{\eps}{\varepsilon}
\newcommand{\lW}{\ell}
\newcommand{\code}[1]{\texttt{#1}}
\title{The Terminal Highway of Langton's Ant on\\Hyperbolic Square Tilings:\\A Uniform Computer-Assisted Theorem}
\author{T. daesaka}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that the all-white two-colour Langton ant on the regular hyperbolic square tiling $\{4,q\}$, for every integer $q\ge7$, returns to its starting square exactly eleven times and then escapes every finite region. Its binary read sequence is ultimately periodic, with an explicitly determined least period of degree eleven and least preperiod of degree nine in $q$. The proof combines a fixed nested word grammar, a faithful right-angled Coxeter representation, exact colour-language composition, and a finite-model argument on cyclic phase labels. We show that copies of the terminal word separated by five or more periods have disjoint supports, and that the prelude is disjoint from the fifth and all subsequent copies. Consequently only five copies need be checked for infinite-time legality. A parity-sensitive protected-interval compression transfers any colour counterexample to some $7\le q\le534$. All 528 parameters in this range pass exact compressed-language tests, together with 5,096 support-intersection tests up to $q=202$. The finite computations use exact normal words, not a finite quotient or a sampled numerical trajectory. A separate origin-address certificate establishes the complete return list. The result concerns a homogeneous initial board and does not assert a highway theorem for arbitrary initial configurations.
\end{abstract}

\section{Introduction}
Langton's ant is a deterministic walker that couples its motion to a one-bit memory at each cell. Its planar dynamics display the familiar phenomenon of a periodic read sequence with a persistent spatial drift, usually called a highway. Related work studies the ant's computational universality and symbolic dynamics \cite{complexity,generalized,symbolic}. Passing from square grids to hyperbolic regular square tilings changes both the geometry of motion and the possible period scales. The parameter $q$ in $\{4,q\}$ counts the squares at a vertex; in this paper it is an arbitrary integer at least seven.

Earlier work \cite{p6,p10,p11} identified hierarchical motion words and certified the early return times, including the eleventh return. Many of the repeated bodies of those words are finite-order rotations, so a continuation by indefinitely higher rotational units is a natural possibility. We show instead that the actual trajectory for the whole range $q\ge7$ reaches its final return and enters a persistent infinite-order motion. The same word grammar works for every such valence.

Our proof has two logically distinct reductions. In the time direction, disjointness of distant supports makes the colour legality of five copies sufficient. In the parameter direction, any counterexample to this finite-word legality has a compressed witness at a bounded valence, independently of the sizes of the words. The resulting finite computations use exact integer arithmetic and canonical group words. They are not an extrapolation from a finite number of valences. We also give a separate finite reduction for all visits to the initial square; thus the final return count can be checked directly from the grammar rather than being inferred from an assumed continuation of earlier return formulas.

\subsection{Definitions and main result}
The ant enters a square through a side, reads the current bit, flips it, and crosses the next clockwise side for bit $0$ or the previous side for bit $1$. Every square initially has bit zero. Time $t$ is the number of updates already performed; the square at $t$ is the one about to be read. A return is a visit to the starting square at positive time, regardless of entering side. A \emph{formal word} specifies the turns without requiring them to match the current colours. The \emph{support} of a finite formal word is the set of its pre-update squares; its endpoint is not counted unless it occurs as a pre-update square. A highway here means an ultimately periodic read word whose blocks are related by an infinite-order spatial isometry and whose trajectory escapes every finite set of squares. The changing board itself need not repeat.

\begin{theorem}[Terminal highway]\label{main}
For every integer $q\ge7$, the ant on the all-white $\{4,q\}$ tessellation has the infinite read word
\begin{equation}\label{mainword}
P_{11}E V^\infty,\qquad V=Z_{11}E,
\end{equation}
where the finite words are explicitly specified in Appendix~\ref{grammar}. The ant visits the initial square at $t=0$ and at precisely eleven positive times. The last of them is
\begin{align}
R_{11}(q)={}&q^{11}-17q^{10}+114q^9-358q^8+348q^7\notag\\
&+1078q^6-3985q^5+5279q^4-2765q^3-32q^2+168q.
\end{align}
The trajectory escapes every finite set of squares. The least read period $p(q)$ and least read preperiod $\tau(q)$ are
\begin{align}
p(q)={}&2q^{11}-33q^{10}+207q^9-557q^8+190q^7\notag\\
&+2449q^6-5769q^5+5196q^4\notag\\
&-1671q^3+3q^2-20q+4,\\
\tau(q)={}&3q^9-39q^8+174q^7-214q^6-591q^5+1972q^4\notag\\
&-1644q^3+27q^2+114q+1.
\end{align}
In particular, $\tau(q)<R_{11}(q)$: the infinite periodic read pattern already begins before the last return.
\end{theorem}

The remaining first ten positive return times are
\[
\begin{array}{ll}
R_1=q, & R_2=2q,\\
R_3=q^2, & R_4=q^3-3q,\\
R_5=q(q^2+q-5),& R_6=2q(q^2-4).
\end{array}
\]
\begin{align*}
R_7&=q^9-13q^8+58q^7-70q^6-207q^5\\
&\quad+670q^4-500q^3-87q^2+41q,\\
R_8&=R_7+q,\\
R_9&=2q^9-26q^8+116q^7-142q^6-399q^5\\
&\quad+1321q^4-1072q^3-30q^2+77q,\\
R_{10}&=R_9+q.
\end{align*}
These agree with the previously certified return formulas. For $q=7$ the least read period is $134{,}711{,}203$, although the preperiod is only $8{,}593{,}243$. They must be distinguished from the length of the convenient prelude $P_{11}E$ used to verify the highway.

\begin{table}[ht]
\centering
\caption{Exact evaluations of the main polynomials. The theorem is uniform in $q$, not restricted to these examples.}
\begin{tabular}{rrrr}
\toprule
$q$ & $R_{11}$ & Least preperiod $\tau$ & Least read period $p$\\
\midrule
7 & 69,928,733 & 8,593,243 & 134,711,203\\
8 & 532,927,296 & 45,019,729 & 1,056,387,620\\
9 & 2,895,609,519 & 178,792,651 & 5,819,733,913\\
10 & 12,409,523,480 & 584,979,841 & 25,122,389,104\\
\bottomrule
\end{tabular}
\end{table}

\section{Faithful algebra and exact colour composition}\label{alg}
\subsection{The marked-frame group}
Let $r$ denote the clockwise quarter-turn at the initial square centre and $h$ the half-turn at the midpoint of its entering side. Bit updates act on the right by $a=rh$ and $b=r^{-1}h$. The vertex--vertex--centre triangle has angles $\pi/q,\pi/q,\pi/2$. Its reflection group gives the faithful orientation-preserving subgroup
\[
G_0=\langle a,b\mid a^q=b^q=(ab^{-1})^2=1\rangle.
\]
Here the two vertex classes of the bipartite square tessellation are preserved. The initial square stabilizer in $G_0$ is $H_0=\{1,c\}$, where $c=ab^{-1}$ is its half-turn. The cell of a frame $g$ is the coset $gH_0$.

For computations extend by an involution $s_0$ exchanging $a$ and $b$ and define $s_j=a^js_0a^{-j}$. The defining relations become
\begin{equation}
G=\W\rtimes C_q,\qquad
\W=\langle s_j\ (j\in\Cq)\mid s_j^2=1,\ [s_j,s_{j+1}]=1\rangle.
\end{equation}
Indeed, eliminating $b=s_0as_0$ changes $(ab^{-1})^2=1$ into commutation of $s_0,s_1$; conjugation generates the other commutations, and $a^q=1$ supplies cyclic transport. Write $\sigma(s_j)=s_{j+1}$ and
\[
(w,k)(v,l)=(w\sigma^k(v),k+l),\quad
a=(1,1),\ b=(s_0s_1,1),\ c=(s_0s_1,0).
\]
All indices and phases are modulo $q$. At phase $k$ the two representatives of the same cell have Coxeter words differing by right multiplication by $s_ks_{k+1}$. Equivalently, two frames represent the same cell precisely when their relative frame belongs to $H_0$. The extension does not identify any additional physical squares.

We use the standard normal form of a right-angled Coxeter group \cite{davis}. A word is reduced if no two equal letters can be brought together by commuting exchanges; reduced representatives of an element differ only by those exchanges. Thus exact equality is decidable by cancellations and canonical sorting. The length $\lW(w,k)$ is the reduced $\W$-word length and satisfies the triangle inequality. Normalizing a cell at phase $k$ amounts to applying $\sigma^{-k}$ to both representatives, so the two normalized words always differ by right multiplication by $s_0s_1$.

\subsection{Exact summaries of finite words}
For a formal word $A$ let $\mathcal V_A$ be its support, $\mathcal B_A$ the cells whose first read is $1$, $\mathcal F_A$ the cells whose last read is $0$ (hence the prescribed bit after the last flip is $1$), and $d_A$ the number of pairs of consecutive reads at the same cell with equal prescribed bits. All these refer to the formal walk started at the identity frame, not to a presumed legal walk. The endpoint $g_A$ is determined by the word alone.

\begin{lemma}[Exact concatenation]\label{summary}
Upon transporting all summary sets of $B$ by left multiplication by $g_A$, the summary for $AB$ is
\begin{align}
\mathcal V_{AB}&=\mathcal V_A\cup\mathcal V_B,\\
\mathcal B_{AB}&=\mathcal B_A\cup(\mathcal B_B\setminus\mathcal V_A),\\
\mathcal F_{AB}&=\mathcal F_B\cup(\mathcal F_A\setminus\mathcal V_B),\\
d_{AB}&=d_A+d_B+
\len{(\mathcal F_A\cap\mathcal V_B)\mathbin{\triangle}(\mathcal B_B\cap\mathcal V_A)}.
\end{align}
If $X$ is the initial black-cell set, $A$ is legal exactly when $d_A=0$ and $X\cap\mathcal V_A=\mathcal B_A$; the final black set is $(X\setminus\mathcal V_A)\cup\mathcal F_A$.
\end{lemma}
\begin{proof}
For each cell the first visit to the concatenation is taken from the first word that visits it; the last visit is taken from the last such word. The only new consecutive-read pair occurs at a cell visited in both words and joins its last read in $A$ to its first in $B$. It violates alternation precisely when the final prescribed colour in $A$ differs from the initial prescribed colour in $B$. The last formula counts just these cells. Legality is exactly alternation starting with the actual initial bit at every visited cell. The final-colour statement follows from the last flip.
\end{proof}

\subsection{Canonical finite languages}
For a fixed $q$, each summary set is stored separately for each phase. Both representatives of a cell are stored, represented by the reverse of the lexicographically least reduced word for the inverse of the normalized Coxeter word. This is a bijective code of group elements. Cardinalities are divided by two when counting physical cells. The data structure is a finite trie whose identical suffix subtrees are shared in a directed acyclic graph (DAG). Nodes are equal only when their terminal flags and all labelled child links agree; hashing can speed lookup but does not replace this equality test.

Left multiplication by $s$ on the group corresponds to right multiplication by $s$ on the inverse before reversing its word. In the reversed representation scan the maximal initial segment of letters commuting with $s$ or equal to $s$. If $s$ is encountered before a noncommuting obstacle, delete it. Otherwise insert $s$ immediately after the last letter greater than $s$ in this segment, or at the beginning if there is no such letter. This is the standard insertion/cancellation rule for a lexicographically minimal reduced representative, expressed in reverse order. On a trie it acts by recursion on the shorter suffixes: keep three sets of outputs (not yet inserted, inserted, cancelled), then take their union after resolving the first class by prefixing $s$. Set union, intersection, difference and symmetric difference use synchronized child recursion. Consequently the manipulation is exact even for a very large represented language.

For transport by $(v,k)$ a word in phase $t$ moves to phase $u=k+t$ and is left multiplied, in normalized coordinates, by $\sigma^{-u}(v)$. The original normalized word itself is unchanged by cyclic relabelling. Lemma~\ref{summary} therefore applies at any finite grammar depth without constructing the expanded walk. Later implementations store the three membership bits together at terminal nodes and count a mismatch for each common cell as above. Repetitions can be assembled by binary powers or, for a body conjugate to a one-step rotation, by a sliding-window product of its phase-shifted summaries. The latter uses two stacks of ordered products; it makes no commutativity assumption. Contiguous equal-child runs may be stored as intervals rather than individual edges. These are exact storage and evaluation changes, not geometric or statistical approximations.

\section{The terminal isometry and a finite time window}\label{time}
Set $U=P_{11}E$, $S=g_U=g_E$ and $T=g_V$ using the grammar in Appendix~\ref{grammar}. All variable-repeat endpoints have order dividing $q$, since each is conjugate to $a^{\pm1}$ or $b^{\pm1}$. The symbolic endpoint of a repeat with exponent $q-c$ is thus computed by the fixed power $-c$. This gives $g_{P_{11}}=1$, $\lW(S)\le10$, and
\begin{align}
T&=(P,0)(C,4)(P,0)^{-1},\\
P&=s_0s_3s_1s_3s_4s_{-1},&
C&=s_{-3}s_{-5}s_{-1}s_0.
\end{align}

\begin{lemma}[Unbounded drift]\label{drift}
For every $q\ge7$ and $n\ge1$, $\lW(T^n)=4n+12$. Moreover the supports of $U,V$, when both cell representatives are included, have respective length bounds $22,28$.
\end{lemma}
\begin{proof}
The word for $T^n$ is
\[
P C\sigma^4(C)\cdots\sigma^{4(n-1)}(C)\sigma^{4n}(P^{-1})
\]
at phase $4n$. Each block $C$ contains four distinct letters. The words $PC$, $C\sigma^4(C)$, and $C\sigma^4(P^{-1})$ have reduced lengths $10,8,10$. This is a finite signed-label test (check $q=7,\ldots,15$; thereafter all comparisons stabilize), also reproduced by \code{next/period\_bounds.py}. No letter can commute with all four distinct letters of a complete $C$ block; any potential cross-block cancellation must therefore be within adjacent blocks, already excluded by these checks. The displayed full word is reduced and has length $4n+12$.

For the support bounds, enumerate the grammar leaves with repeat indices left symbolic as in Section~\ref{affine}. A fixed prefix and a conjugated power with order $q$ have a bounded number of wall labels, independently of the index. Cancel pairs whose equality and commutation are identities of the affine labels. The maximal remaining numbers of labels in the 20,819 leaves of $U$ and 31,392 leaves of $V$ are $20,26$. Appending the other cell representative adds at most two. These finite grammar enumerations, performed by the same script, give the stated bounds.
\end{proof}

For copies of $V$ at positions $ST^i$ and $ST^j$, any common cell yields $\lW(T^{j-i})\le56$. By Lemma~\ref{drift}, disjointness follows for $j-i\ge12$. Similarly $U$ and copy $i$ are disjoint for $i\ge13$, since an intersection would require $\lW(T^i)\le22+10+28=60$. To sharpen these bounds we use a finite-model lemma below.

\begin{proposition}[Uniform support separation]\label{support}
For all integers $q\ge7$,
\begin{align}
\supp(V)\cap T^i\supp(V)&=\varnothing &&(i\ge5),\\
\supp(U)\cap ST^i\supp(V)&=\varnothing &&(i\ge4).
\end{align}
\end{proposition}
The proof is in Section~\ref{contacts}. In particular, the support of a copy of $V$ cannot touch cells visited more than four copies earlier.

\begin{lemma}[Five copies suffice]\label{window}
Assume Proposition~\ref{support}. If $UV^5$ is legal from the all-white board, then $UV^\infty$ is legal from that board.
\end{lemma}
\begin{proof}
Number copies of $V$ by $i=0,1,\ldots$. The history at any cell of copy $i\ge4$ comes only from the preceding four copies, or from the initially white board if none visited it. There is no contact with $U$. The whole arrangement of the preceding four copies and the current copy at $i\ge4$ is the left translate, by $ST^{i-4}S^{-1}$, of the corresponding arrangement for $i=4$. For each cell, the last preceding read and its colour, or the absence of a preceding read, are preserved by this translate. The legality test of Lemma~\ref{summary} is identical. The first five copies supply the base case, and induction extends the legal sequence, including every finite prefix of it.
\end{proof}

Also, any returned frame in copy $i$ has length at least $4i+12-10-28$ for $i\ge1$. In particular the formal walk escapes every finite set of physical squares; taking either representative of each cell changes length by at most two.

\section{Affine leaves and cyclic compression}\label{affine}
\subsection{Leaf labels and their protected intervals}
A grammar leaf is a syntactic bit together with one integer index $x_j$ for each enclosing variable repetition, $0\le x_j<q-c_j$, $0\le c_j\le7$. A syntax path records ordered concatenation edges and repeat edges. The time order is determined by the first differing branch or, within a shared repetition, the first differing index. All fixed concatenations are expanded in the syntax tree, while repetitions remain symbolic. The word length at every node is an integer polynomial in $q$.

For each leaf let $d$ be its repetition depth. The pose of its pre-update cell is the product of the fixed prefixes of its concatenation edges and the indexed powers of its repeat bodies. For example, $b^x=(s_0s_x,x)$ and $a^x=(1,x)$. A conjugated rotation has a bounded affine label word, even for large $x$. The grammar recursion checks the following properties on every leaf: the repetition coefficients in the accumulated phase are $\eps_j\in\{-1,1\}$, and each wall label and the final phase takes the form $z_j+b$ with $z_j=\sum_{r\le j}\eps_r x_r$, $z_0=0$, and $b$ a fixed integer. Static reductions cancel only identical affine labels separated by universally commuting labels. Put $t_j=z_j+h_j$ where $h_j$ is the constant contribution to phase just before the corresponding repetition, $h_0=0$. Then each label is of the form $t_j+\beta$. For a left-translated copy, add its fixed starting phase to $h_j$ for $j>0$ and add its own wall labels to the fixed anchor list.

The admissible difference between adjacent phase variables is characterized by
\[
t_j\ne t_{j-1}+(h_j-h_{j-1})-\eps_j v,
\qquad v=1,\ldots,c_j .
\]
The index zero position is the same expression with $v=0$. Its cyclic distance in direction $\eps_j$ to $t_j$ determines $x_j$. Protect it as well when time order matters.

For each variable, protect the shortest integer interval of offsets that contains: the offset $0$, every wall label belonging to that variable, the zero and forbidden positions of its next index, and, for the final phase, the two stabilizer labels. For the anchor $t_0=0$, also include $0,1$ and all fixed wall labels. The whole integer interval is protected, not just the listed offsets. Reduction of a relative group word and the coset test depend only on label equalities, adjacencies, and phase equality. The time order comparison depends on the cyclic order relative to the protected index-zero position. Therefore deleting a label in a nonprotected gap of at least two points, retaining at least one nonprotected point in that gap, preserves all those predicates. It preserves every within-interval offset, since it never cuts a protected interval, and it cannot make separated protected points adjacent. Reconstructing $x_j$ from the directed distances gives valid indices of precisely the same leaf at the new $q$. We delete with the anchor zero held fixed.

\subsection{Exact enumeration of the interval data}
The finite grammar procedure used to obtain the numerical bounds is as follows.
\begin{enumerate}
\item Traverse the grammar from its root, retaining a list of fixed endpoint prefixes and one variable endpoint power per repeat edge. At a bit, multiply these lists symbolically, using conjugated rotation powers, and perform the static label cancellations.
\item Record the accumulated phase coefficients and assign each wall label to its prefix phase $z_j$. Compute $h_j$ by accumulating the constant phases at repeat entries.
\item For each copy placement, translate the constant labels and collect the protected offsets described above. For each unanchored, nonfinal phase, take the minimum and maximum and the set of offsets occurring an odd number of times in the leaf's reduced symbolic wall word.
\item Record maxima of interval lengths, interval counts, and the parity-pattern data; these maxima are over all syntax leaves, not a selection of numerical indices.
\end{enumerate}
The procedure is implemented in \code{allq/protected\_bands.py} and the scripts listed in Appendix~\ref{repro}. All predicates used in the finite-model argument are explicitly preserved by deletion and lifting. This is why a finite parameter bound is meaningful here.

\section{Uniform contact exclusion}\label{contacts}
A support intersection is a pair of leaves in the same cell, with no time-order constraint. We can remove every intermediate phase variable that occurs in neither a wall label nor the final phase. For consecutive retained variables keep the original one-step admissibility condition. Between retained variables with at least one removed variable, the possible net difference is unrestricted for $q>14$: any two permissible difference sets have sizes at least $q-7$, and the sum of their sizes exceeds $q$. Their sum in $C_q$ is all of $C_q$ (translate the negative of one set and intersect the other). Further nonempty summands do not change this conclusion. Thus a projected witness can be completed at the new parameter whenever $q>14$.

Keep the offset hulls of these retained phases and the forbidden offsets for adjacent retained variables. If the combined hulls have at most $L$ protected points and at most $m$ components, $q>L+m$ forces a nonprotected gap of at least two points. One deletion preserves cell equality and all constraints of the projected witness; omitted variables can be restored. Any intersection counterexample above the resulting bound can therefore be reduced to the bound.

The explicit two-leaf bounds computed by this procedure are given in Table~\ref{tab:contact}. They include a fixed anchor band and a common final-phase band. Only the distances not excluded by Lemma~\ref{drift} require the finite checks. The overall bound is $202$.
\begin{table}[ht]
\centering
\caption{Contact compression cutoffs for the two placed supports.}\label{tab:contact}
\begin{tabular}{crr}
\toprule
$i$ & $\supp(V)$ versus $T^i\supp(V)$ & $\supp(U)$ versus $ST^i\supp(V)$\\
\midrule
0 &150&154\\
1 &154&158\\
2 &158&162\\
3 &162&166\\
4 &166&170\\
5 &170&174\\
6 &174&178\\
7 &178&182\\
8 &182&186\\
9 &186&190\\
10&190&194\\
11&194&198\\
12&198&202\\
\bottomrule
\end{tabular}
\end{table}

The exact trie computations for all $q=7,\ldots,202$ test both types of intersection at all thirteen distances in the table, a total of $196\cdot13\cdot2=5{,}096$ queries. Every period-period intersection with $i\ge5$, and every prelude-period intersection with $i\ge4$, is empty in the range tested. By the compression argument and the coarse distance bounds of Section~\ref{time}, these exclusions hold for every $q\ge7$. This proves Proposition~\ref{support}. The finite test is not intended to assert that the bound is universally attained at distance four.

\section{A finite-model theorem for colour legality}\label{color}
The finite word to be tested is $UV^5$. A colour failure on an all-white board has exactly one of the following forms:
\begin{enumerate}
\item a black read at a cell with no previous visit;
\item two same-bit reads at a common cell, with no intervening visit to that cell.
\end{enumerate}
Call the one or two specified events the outer witness. A possible preceding/intervening event at their common cell is an inner event. The difficulty of compressing a bad witness is that deletion must not introduce such an inner event. We show that one can lift any alleged new inner event back to the original circle.

The leaf enumeration of $U$ and the five placements of $V$ yields a uniform fixed anchor band $[-6,41]$ of 48 points, and a band $[-14,5]$ of 20 points relative to the common final phase. The latter includes the two labels of the cell stabilizer. The remaining \emph{free} intervals of a single leaf have total length $L\le42$ and number $m\le10$. Each interval is assigned its odd-label mask: its points at which that variable contributes an odd number of occurrences of a wall generator. Let $c$ be the sum of the mask sizes, $o$ the number of nonempty masks, and $e$ the number of nonempty masks whose interval left endpoint is not an odd point. These are counts of labelled intervals and occurrences, so overlaps do not confuse their definitions. For depth zero all offsets are fixed; there are no free intervals. All ranges in this section are verified by the finite syntactic enumeration, independently of valuations of the phase indices.

\subsection{Parity limits on an inner event}
The abelianization of $\W$ is $(\Z/2\Z)^q$. Two poses of the same cell have equal final phase, and their parity vectors differ at most at the two stabilizer labels (either neither or both). In a nonprotected outer gap $I$ of $g$ points, the fixed anchor band, common final-phase band and all outer wall labels are absent. Thus any inner event at that cell must have even total odd-mask multiplicity at each point of $I$. Assume for the moment that its free intervals cover $I$ completely. Write $n_x$ for the number of those intervals containing $x$ and $r_x$ for the number whose odd mask contains $x$. Then
\begin{equation}\label{loss}
L-g-\frac c2
=\sum_{x\in I}(n_x-1-r_x/2)+\sum_{x\notin I}(n_x-r_x/2).
\end{equation}
For $x\in I$ we have $n_x\ge1$, $r_x\le n_x$ and $r_x$ even, so each summand is nonnegative. The other summands are nonnegative as well. This yields $g\le L-\lceil c/2\rceil$.

A stronger combinatorial bound uses the left endpoints. In the applications below $q>534$ before deletion, and the complementary arc of the chosen gap contains at least the 48-point anchor band. Each free interval has length at most 42 and cannot simultaneously cross the two ends of the gap via the complement. Hence intervals touching the gap can be lifted consistently to an integer line containing it. Order them by their left endpoints, breaking ties arbitrarily. For an interval counted in $e$, charge one unit of the nonnegative loss in \eqref{loss} if its even left endpoint is outside $I$ or is covered by another interval earlier in that order. These charges do not exceed the loss. Outside $I$, for each even incidence the contribution to $n_x-r_x/2$ is one. Inside $I$, if $r_x\ge2$ then $n_x-1-r_x/2\ge n_x-r_x$, and if $r_x=0$ there are at most $n_x-1$ intervals with a previously covering interval at their left endpoint.

An uncharged interval of this type must start an overlap-connected component inside $I$. If the component has only one nonempty odd mask, all its odd points must lie outside $I$, by parity. Since its first interval starts in $I$, this is possible only for a component crossing the right boundary; there is at most one such component, with no odd points allowed to the left of its start. Every other uncharged component has at least two nonempty odd masks. Thus at most $\lfloor o/2\rfloor+1$ such intervals remain uncharged, and
\begin{equation}\label{inner}
g\le L-\lceil c/2\rceil-\max(0,e-\lfloor o/2\rfloor-1).
\end{equation}
Intervals lying entirely outside the gap may be charged directly and do not affect the component argument. The integrality of $g$ accounts for the ceiling.

There are 52,211 local syntax leaves in $U$ and $V$. Their free-interval data have 3,627 distinct multisets of interval lengths and odd masks. Copy translations do not change these data. Taking the maximum of the right side of \eqref{inner} over this explicitly generated finite set gives $32$ (the simpler first bound gives $36$). Therefore no inner event at the required cell can cover a nonprotected outer gap of at least 33 points.

\subsection{Parity limits on two outer events}
For two outer events at a common cell, let $(L_i,m_i,c_i,o_i)$ be their free-interval data. Outside the anchor and common-phase bands, the combined odd multiplicity is even. Each point in either band contributes zero new union length. At every covered point outside the bands, subtracting from the summed free lengths to obtain their union removes at least half the odd-mask multiplicity there, by the same pointwise argument. The number of protected points is thus bounded by
\begin{equation}\label{outerpts}
68+L_1+L_2-\left\lceil\frac{c_1+c_2}{2}\right\rceil.
\end{equation}
For the number of connected components, start with two bands and $m_1+m_2$ intervals. A component containing odd masks but no band must contain at least two such intervals; a component containing a band absorbs any odd-mask intervals in it. Merging therefore reduces the initial component count by at least $\lceil(o_1+o_2)/2\rceil$. The number of components is bounded by
\begin{equation}\label{outercomp}
2+m_1+m_2-\left\lceil\frac{o_1+o_2}{2}\right\rceil.
\end{equation}
For a single outer event we cannot impose these parity conditions, and use the unrefined bounds $68+L$ and $2+m$.

\begin{lemma}[Valence cutoff for colour counterexamples]\label{cutoff}
If $UV^5$ is not a legal all-white read word for some integer $q\ge7$, there exists a counterexample with $7\le q\le534$.
\end{lemma}
\begin{proof}
If a bad outer witness has at least 34 consecutive nonprotected points, delete one of them. The outer leaf (or both outer leaves), its read bits, its cell relations and its time-order predicates are preserved. The gap has at least 33 points after deletion. Suppose a new inner event exists there in the sense of the bad-witness constraint: it visits the common cell at an earlier or intervening time. Its free intervals cannot cover the whole remaining gap, by \eqref{inner}. There is at least one point unprotected also for the inner event. Insert a new point on an edge incident to this unprotected point; such an edge cannot lie inside a protected interval or connect two protected adjacent points. All protected offsets, equalities, adjacencies and cyclic-order predicates of the three leaves are preserved. The anchor and common phase bands were included from the outset. Since no outer protected point was inside the chosen gap, the outer witness returns to its original coordinates regardless of the actual insertion edge in that gap. The lifted inner event is therefore an earlier/intervening event at the same cell in the original circle, a contradiction. So the reduced witness remains bad.

It remains to guarantee a gap. For a union of $P$ protected points in at most $M$ components, all nonprotected gaps having size at most $33$ implies $q\le P+33M$. The maximum over the generated profiles for the single-event and two-event bounds, respectively, is
\begin{align*}
68+66+\max(L+33m)&=506,\\
68+66+\max\bigg[ L_1+L_2-\left\lceil\frac{c_1+c_2}2\right\rceil
  +33\left(m_1+m_2-\left\lceil\frac{o_1+o_2}2\right\rceil\right)\bigg]&=534.
\end{align*}
The two-event maximum ranges over all pairs of profiles (including incompatible ones, a safe overestimate). If $q>534$, deletion as above is possible. Iteration reduces the bad witness to $q\le534$, remaining at all times in $q\ge7$. No numerical information about the expanded word at the large parameter is needed.
\end{proof}

A cruder bound without the endpoint charge in \eqref{inner} would require a larger finite range. The proof uses the conservative bound $534$ throughout; it does not require any SMT refinement of it.

\section{Exact finite computations}\label{finite}
For every $q=7,\ldots,534$ the complete word $U$ and at least the first five copies of $V$ are evaluated by Lemma~\ref{summary}. At each copy the internal alternation count and initial-black-set condition are checked, and its support is tested for origin membership. The stored audit also confirms that all evaluated word lengths equal their symbolic polynomial lengths. Early versions evaluated fourteen copies, which is more than required by Lemma~\ref{window}. The coverage is given in Table~\ref{tab:finite}; there are no gaps in the parameter list.

\begin{table}[ht]
\centering
\caption{Exact colour-language computations. The implementations differ in representation, not in the mathematical legality condition.}\label{tab:finite}
\begin{tabular}{lrrr}
\toprule
Engine & Valences & Parameters & Period checks\\
\midrule
Dense trie & 7--80 & 74 & 1,036\\
Sparse trie & 81--144 & 64 & 896\\
Run-length trie & 145--184 & 40 & 560\\
Five-copy run-length trie & 185--232 & 48 & 240\\
Packed colour trie & 233--479 & 247 & 1,235\\
Slab-packed colour trie & 480--534 & 55 & 275\\
\midrule
Total & 7--534 & 528 & 4,242\\
\bottomrule
\end{tabular}
\end{table}

All 528 parameters pass. There are zero colour violations, zero additional origin visits in the tested copies and zero unresolved parameters. The sum of the lengths of the formal finite words represented in these tests is
\[
481{,}876{,}098{,}170{,}476{,}822{,}180{,}698{,}715{,}609{,}823.
\]
This is a count of formal read positions represented by compressed languages, not the number of executed single-step updates. The stored scripts and logs permit the tests and all finite bounds to be reproduced. The integer counters used in the tests fit the stated 128-bit representation; the packed node and edge fields have checked bounds. Hash-table/cache collisions cannot merge different languages.

We tested the language engine against independent explicit small-word group oracles (132 full words at $q=7,8,9$ for each of two later implementations), against 20,000 random set transports for each of the run-length and packed implementations and 5,000 further slab transports at $q=534$. The centred rotation-window algorithm was compared with sequential concatenation on 160 repeated nodes in each of two implementations, including all phases and all summary sets. At $q=300$ the three-language run-length, integrated packed, slab and experimental garbage-collected engines agreed on all recorded node/period summaries. The endpoint-loss inference was also checked on 318,845 enumerated or random interval configurations, comprising 760,425 parity-even runs. These tests help audit implementations; they are not substitutes for the preservation lemmas.

By Lemma~\ref{cutoff}, absence of a finite counterexample through $534$ implies legality of $UV^5$ for all $q\ge7$. Proposition~\ref{support} and Lemma~\ref{window} extend it to $UV^\infty$. Because the ant is deterministic and the geometric word starts with the correct frame, this is precisely its actual read sequence. This establishes \eqref{mainword}.

\section{The complete list of origin visits}\label{origin}
We now certify the return count directly from the grammar, without assuming the earlier return theorem. The prelude $U=P_{11}E$ contains exactly the twelve marked origin reads, at $0,R_1,\ldots,R_{11}$, whose polynomials are displayed in Section~1. This assertion is about the formal word, independent of legality.

\begin{proposition}[All origin reads in the prelude]\label{originpre}
For every integer $q\ge7$, the set of pre-update origin times of $U$ is precisely $\{0,R_1,\ldots,R_{11}\}$.
\end{proposition}
\begin{proof}
The twelve candidate times have specific syntax paths in $U$. To construct their addresses, descend through the grammar by cumulative child length or quotient and remainder by the repeated-body length. The paths and indices were initially located at two integer parameters, and are then verified symbolically: each repeat index has the form $\alpha q+\beta$ with $\alpha\in\{0,1\}$ and fixed $\beta$; the index bounds for every $q\ge7$ and strict ordering of the twelve times follow by checking nonnegative coefficients after substituting $q=7+x$. The sum of lengths of the preceding branches and indexed bodies is identically the stated time polynomial at each marker. For each of these leaves, substitute its affine indices in the group pose; their residues replace the indices by the constants $\beta$. The resulting fixed signed-label pose satisfies the origin coset test for all $q\ge7$: test up to the maximum signed-label difference (including $0,1$) plus two, beyond which all equality, adjacency and phase-zero predicates stabilize. Thus all twelve markers are genuine origin events. This calculation is implemented in \code{origin\_audit/markers.py}; its output lists the full addresses, including every repeat index.

Consider any additional origin read. Use the one-leaf protected intervals of Section~\ref{affine}, including the anchor labels $0,1$. At a leaf whose syntax path coincides with a marker, also protect the target-index positions relative to the preceding phase: an index $\alpha q+\beta$ is characterized by
\[
t_j=t_{j-1}+(h_j-h_{j-1})+\eps_j\beta\pmod q.
\]
All equalities or inequalities against the marker indices are thereby preserved under deletion. If the path differs from every marker, no extra protection is necessary. The one-leaf cap, obtained by summing each protected interval's length plus one and maximizing over all 20,819 leaves, is $64$ (the maximum on the twelve marked paths is $18$). If $q>64$, at least one nonprotected gap has two or more points. A deletion retains the origin relation and the fact of being a nonmarker event, by Section~\ref{affine}. Iterating shows that a nonmarker origin read at any $q\ge7$ would imply one with $7\le q\le64$.

For this finite range we generated exact local supports in the sparse normal-word trie. To enumerate \emph{all} origin occurrences rather than just support membership, descend into every child whose local support contains the inverse of its placed frame, normalized by phase. Both cell representatives are stored, so one representative suffices for this test. The child length gives the cumulative time advance; recurse until a bit, where the frame is tested against $H_0$. A child without that support membership cannot contain an origin visit, and no other branch is pruned. This depth-first enumeration retains multiplicities and outputs the complete ordered list of origin-read times. For all 58 integers $q=7,\ldots,64$, exactly twelve times were returned, agreeing term by term with the twelve polynomials. A separate target-directed group-word recursion agrees for $q=10,\ldots,20$. The verified coverage excludes every finite counterexample and therefore every additional origin read.
\end{proof}

\begin{proposition}[No origin reads in the infinite tail]\label{origintail}
For all $q\ge7$ and $i\ge0$, $ST^i\supp(V)$ does not contain the origin square.
\end{proposition}
\begin{proof}
For $i\ge4$ this follows from Proposition~\ref{support}: $\supp(U)$ contains the origin. For $i=0,1,2,3$, apply the same one-leaf compression without marker restrictions, to the corresponding placed word $ST^iV$. The maximal sums of interval lengths plus interval counts are respectively $71,74,78,82$ (enumeration by \code{allq/protected\_bands.py}, which also verifies the fixed bands). An origin counterexample in any of these copies therefore exists at some $q\le82$ if it exists at all. Every one of those copies has been tested for origin membership in the finite colour audit, with zero such visits. This proves the claim.
\end{proof}

Every endpoint of a finite component is the first pre-update read of the next component in the infinite word, so no endpoint visit is omitted. Propositions~\ref{originpre} and \ref{origintail} together with the actual legality established in Section~\ref{finite} prove the return assertion of Theorem~\ref{main}. In particular there is no twelfth positive return. The escaping trajectory assertion is Lemma~\ref{drift}.
\section{Least read period and least preperiod}\label{least}
\subsection{Primitivity of the repeated word}
Lengths are computed by $|AB|=|A|+|B|$ and $|A^k|=k|A|$. Let $N_1$ denote the number of ones in $V$ and $N_{11}$ the cyclic number of adjacent pairs of ones, including the final-to-first pair. Both counts have elementary concatenation recursions: add the counts of both words, adding one pair exactly when the joining bits are both one; a repeat adds the corresponding boundary pair at every join. For $q\ge8$ all variable repeats in $V$ are nonempty. Substitution of the explicit grammar gives $|V|=p(q)$ of Theorem~\ref{main} and
\begin{align*}
N_1(q)={}&4q^{10}-72q^9+531q^8-2062q^7+4497q^6-5390q^5\\
 &+3154q^4-670q^3+142q^2-115q-3,\\
N_{11}(q)={}&2q^{10}-37q^9+287q^8-1220q^7+3116q^6-4880q^5\\
 &+4420q^4-1769q^3-111q^2+131q+22.
\end{align*}
If $V$ were a proper power $D^k$, all three counts would be divisible by $k$. The polynomial resultants (in $q$) are
\begin{align*}
\operatorname{Res}(p,N_1)&=-317091343807701273220864,\\
\operatorname{Res}(p,N_{11})&=74156871214242717694947328.
\end{align*}
Their greatest common divisor is 256. Each resultant is an integer polynomial combination of the input polynomials, hence any common prime divisor at an integer $q$ must be two. However $N_1(q)$ is odd for even $q$ and $p(q)$ is odd for odd $q$. For $q=7$, where a repeat can be empty, direct evaluation of the same recursions gives $(p,N_1,N_{11})=(134711203,33231874,16219743)$ of gcd one. Thus $V$ is primitive for all $q\ge7$; the infinite read word has least eventual period $p$.

\subsection{The earliest start of the periodic tail}
Write $V=Z_{11}E$. Because $P_{11}E(Z_{11}E)^\infty=P_{11}(EZ_{11})^\infty$, the periodic suffix certainly starts no later than $R_{11}$. Define the common suffix
\[
J_*=\word{0}\,\mathrm{tail}_9 W_9^{q-5}W_{10}^{q-4}L_0
 W_9^-W_9^{q-4}\mathrm{head}_{10}R .
\]
By literal factorization of the grammar,
\[
P_{11}=P_*J_*,\qquad Z_{11}=Z_*J_*,\qquad
P_*=\mathrm{prefix}\,\widetilde W_9 W_9\mathrm{head}_9Y.
\]
The last bit of $P_*$ is one, whereas $Z_*$ ends in $\mathrm{head}_9$, whose last bit is zero. Thus $J_*$ is the longest common suffix of $P_{11}$ and $Z_{11}$; the periodic read pattern extends backwards exactly $|J_*|$ bits from $R_{11}$ and cannot extend one bit further. Any period valid on a later infinite suffix is a multiple of the primitive period $p$ (otherwise its residue modulo $p$ would give a smaller cyclic period of $V$). So choosing a different period cannot remove this mismatch. The least preperiod is $|P_*|$, whose polynomial expansion is $\tau(q)$ in Theorem~\ref{main}. The calculations, including primitive counts and resultants, are supplied as \code{next/primitive\_period.py} and \code{next/preperiod.py}.

\section{Conclusion and scope}
The infinite-time and infinite-parameter steps in the argument are separate. The exact support-contact bounds give a five-copy memory window; odd-mask interval compression then reduces the legality of that finite word to a finite, exhaustive valence range. A direct origin-address calculation and the infinite-order endpoint finish the last-return and escape statements. The result shows that the early rotational hierarchy terminates in a qualitatively different motion for the specified homogeneous dynamics. It does not establish unrestricted closure of rotation-centre localization for arbitrary hypothetical higher words, nor does it treat $q=3,4,5,6$, nonhomogeneous initial boards, or multiple ants. It is a computer-assisted theorem, not a proof formalized in a trusted proof kernel. Independent external mathematical review of the certificate and compression lemmas remains important.

\paragraph{Data, code and AI assistance.}
The accompanying supplementary archive contains the grammar, C++ exact language implementations, symbolic finite-bound generators, origin-address verifier, logs and auditable aggregate results. The finite checks can be regenerated using the instructions in Appendix~\ref{repro} and the archive README. The paper-specific verification archive is available at \url{https://github.com/daesaka/langton-terminal-highway-verification}. AI assistance was used substantially in the mathematical exploration, code generation, checking and drafting of this work; the present manuscript and its results have not undergone independent external peer review.

\appendix
\section{Complete word grammar}\label{grammar}
Concatenation is denoted by juxtaposition; a superscript denotes literal repetition, with the empty word at exponent zero. Numeric strings are literal bit strings, not integers. For clarity the symbol $U_0$ in this appendix is a lower-level building block, not the entire prelude $U$. Similarly, $T_0$ is a word, not the endpoint isometry $T$. Definitions are in dependency order.
\begin{align*}
Y&=\word{1}^q,\quad X=\word{0}^q,\quad M=\word{1}X,\quad
H=\word{0}M^{q-2}Y,\quad L=\word{0}M^{q-4},\\
I&=\word{0}^{q-1}H^{q-1}L\word{11},\\
W_3&=\word{00}M^{q-3}YH^{q-2}L\word{110},\qquad
W_4=W_3^{q-2}\word{0},\\
J_0&=L\word{11011}\word{0}M^{q-3}Y,\\
K&=Y\word{0}\word{1}^{q-4}H^{q-2}J_0H^{q-2}L\word{110},\\
A&=Y\word{0}\word{1}^{q-4}H^{q-2}\word{0}M^{q-5}\word{11},\\
U_0&=W_4^{q-2}AW_3^{q-4}\word{0},\\
W_5&=W_4^{q-2}KW_3^{q-5}\word{0},\quad
W_6=W_5^{q-5}U_0,\quad G=W_5^{q-6}U_0,\\
W_7&=W_6^{q-3}G,\quad W_8=W_7^{q-2}W_6^{q-5}G,\\
D&=Y\word{0}\word{1}^{q-5}H^{q-2}L\word{110},\\
J&=\word{0}M^{q-3}YH^{q-2}L\word{110},\\
F&=W_7^{q-3}W_6^{q-3}W_5^{q-5}W_4^{q-2}A,\\
B&=FW_3^{q-5}\word{0}W_4^{q-2}D\word{10},\\
Z&=JW_3^{q-5}\word{0}W_4^{q-2}D\word{111}JW_3^{q-6}\word{0},\\
\mathrm{Tail}&=ZW_6^{q-5}G,\qquad
N_2=FW_3^{q-6}\word{0}W_6^{q-4}G,\\
\mathrm{Rest}&=\word{100}(Y\word{0})^{q-3}\word{010011}\mathrm{Tail},\\
\mathrm{head}_9&=W_8^{q-5}BY\word{0}^{q-4},\qquad
\mathrm{tail}_9=\word{0}^3\mathrm{Rest}\,N_2,\\
W_9&=\mathrm{head}_9Y\word{0}\mathrm{tail}_9,\qquad
\widetilde W_9=\mathrm{head}_9\word{0}Y\mathrm{tail}_9,\\
W_9^-&=\mathrm{head}_9\word{0}\mathrm{tail}_9,\\
\mathrm{head}_{10}&=W_8^{q-6}BY\word{0}^{q-5}Y\word{00},\\
W_{10}&=\mathrm{head}_{10}Y\word{000}\mathrm{Rest}\,N_2 W_9^{q-3},\\
L_0&=\mathrm{head}_{10}\word{1}^{q-2}\word{00}\word{1}^{q-2}\word{000}
       (Y\word{0})^{q-4}\word{0110011}ZW_6^{q-4}G,\\
\mathrm{prefix}&=IW_4W_5W_6W_7W_8,\\
P_{11}&=\mathrm{prefix}\,\widetilde W_9 W_9^{q-3}W_{10}^{q-4}L_0
       W_9^-W_9^{q-4}\mathrm{head}_{10}\word{1}^{q-2}\word{0}.
\end{align*}
The new post-return and repeated words are
\begin{align*}
R&=\word{1}^{q-2}\word{0},\qquad T_0=(Y\word{0})^{q-5}Y,\\
C_0&=\word{1}^{q-2}\word{000}T_0\word{00110011}ZW_6^{q-4}GW_9^-,\\
E_1&=R^{q-4}Y\word{00}\word{1}^{q-2}\word{000}T_0\word{001101}
      \word{0}^{q-2}\word{10}C_0W_9^{q-4},\\
E_2&=W_8^{q-6}BY\word{0}^{q-5}Y\word{0100}M\word{10}C_0,\\
E&=E_1E_2,\\
Z_{11}&=W_9^{q-7}W_{10}^{q-4}L_0W_9^-W_9^{q-4}
 W_8^{q-5}FW_3^{q-5}\word{0}W_4^{q-2}D\\
&\quad\word{0}W_3^{q-3}\word{0}W_6^{q-7}GW_9^-W_9^{q-5}
 W_{10}^{q-4}L_0W_9^-W_9^{q-4}\mathrm{head}_{10}R,\\
V&=Z_{11}E,\qquad U=P_{11}E.
\end{align*}
No recursion is implicit in these definitions. Their implementations are \code{base/J2/bridge\_grammar.py}, \code{new/candidate.py}, and \code{next/extra\_grammar.py}. The symbols in the code for $U_0,C_0,T_0$ are respectively \code{U}, \code{C}, \code{T}.

\section{Reproduction and audit trail}\label{repro}
The paper-specific public ZIP contains the verification materials. Requirements for the main checks are Python 3 with SymPy and NumPy, the system libz3 (import dependency), a C++17 compiler, and adequate RAM and disk. The main proof does not use a solver refinement of the colour cutoff. The following table indicates the primary scripts and generated results; the README specifies the complete commands including the six language-engine ranges.
\begin{table}[ht]
\centering
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.45\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}}
\toprule
Procedure & Output / condition\\
\midrule
\code{next/period\_bounds.py} & Endpoint, reduced powers, support radii\\
\code{optimize/contact\_bounds.py} & \code{contact\_bounds.json}: cutoff 202\\
\code{optimize/parity\_bound.py} & Profile ranges and parity data\\
\code{optimize/gap\_patterns.py}\newline\code{optimize/gap\_endpoint\_bound.py} & 3,627 masks, inner bound 32, cutoff 534\\
\code{optimize/audit\_final\_allq.py 534} & \code{final\_results.json}: exhaustive finite check, no missing parameters\\
\code{origin\_audit/markers.py}\newline\code{origin\_audit/verify.py} & Origin-address bound and exact return list\\
\code{next/primitive\_period.py}\newline\code{next/preperiod.py} & Exact period and preperiod polynomials\\
\bottomrule
\end{tabular}
\end{table}
The audit script checks coverage, validity flags, origin-exclusion flags in the repeated copies, and lengths, against the formal polynomial grammar. It is a log-level audit; regenerating the exact languages is required to independently repeat that part of the computation. The archived audit records are not a fresh independent regeneration; earlier exploratory reports are not assumptions of the main theorem.

\end{document}